\documentclass{article}
\usepackage[utf8]{inputenc}
\usepackage{amssymb,amsfonts,amsmath,amsthm,amscd}
\usepackage{graphicx}
\usepackage{enumerate}
\usepackage{soul}
\usepackage[matrix,arrow,curve]{xy}
\usepackage{longtable}
\usepackage{array}
\usepackage{bm}
\RequirePackage{titling}

\newdimen\symskip
\newdimen\defskip
\newdimen\parind
\parind=\parindent
\newdimen\leftmarge
\newdimen\theoremshape
\topsep\defskip
\makeatletter

\newcommand*{\clei}{\nobreak\hskip\z@skip}

\renewcommand{\:}{\textup{:}}
\renewcommand{\~}{\textup{;}}
\DeclareRobustCommand*{\ti}{~\textemdash{} }
\DeclareRobustCommand*{\dh}{\clei\hbox{-}\clei}

\def\thempfn{\ifcase\value{footnote}1\or *\or **\or ***\else\@ctrerr\fi}
\renewcommand\footnoterule{%
  \kern-3\p@
  \hrule\@width1in
  \kern2.6\p@}
\@addtoreset{footnote}{section}
\@addtoreset{footnote}{page}

\renewcommand{\@biblabel}[1]{[#1]}

\def\@maketitle{%
  \newpage
  \vskip0.5em%
  \vskip1.5em%
  \begin{center}\bf\boldmath%
  \let\footnote\thanks%
   {\Large\@author\par}%
   \vskip1em%
   {\LARGE\@title\par}%
   \vskip1em%
   {\large\@date}%
  \end{center}%
  \par
  \vskip1.5em}

\def\@title{\@latex@warning@no@line{No \noexpand\title given}}

\renewcommand\sectionmark[1]{%
 \markright{%
  \ifnum \c@secnumdepth >\z@
   \thesection. \ %
  \fi
 #1}}%
\renewcommand{\section}{\@startsection{section}{1}{0pt}%
{5.5ex plus .5ex minus .2ex}{1.5ex plus .3ex}%
{\center\normalfont\Large\bfseries\sffamily\boldmath}}

\def\@postskip@{\hskip.5em\relax}

\def\postsection{.\@postskip@}
\def\@seccntformat#1{\csname pre#1\endcsname\csname the#1\endcsname\csname post#1\endcsname}
\renewcommand{\thesection}{\textup{\arabic{section}}}

\newcommand{\parr}{\par\addvspace{\defskip}}
\newcommand{\theo}[2]{\newtheorem{#1}{#2}}
\newcommand{\deff}[2]{\newenvironment{#1}{\parr\textbf{#2.}}{\parr}}
\theo{theorem}{Theorem}
\theo{lemma}{Lemma}
\theo{prop}{Proposition}
\theo{stm}{Statement}
\theo{imp}{Corollary}
\deff{df}{Definition}
\deff{note}{Note}

\def\@begintheorem#1#2[#3]{%
  \deferred@thm@head{\the\thm@headfont \thm@indent
    \@ifempty{#1}{\let\thmname\@gobble}{\let\thmname\@iden}%
    \@ifempty{#2}{\let\thmnumber\@gobble}{\let\thmnumber\@iden}%
    \@ifempty{#3}{\let\thmnote\@gobble}{\let\thmnote\@iden}%
    \thm@notefont{\bfseries\upshape}%
    \indent%
    \thm@swap\swappedhead\thmhead{#1}{#2}{#3}%
    \the\thm@headpunct
    \thmheadnl 
    \hskip\thm@headsep
  }%
  \ignorespaces}
\renewenvironment{proof}{\parr\pushQED{\qed}\normalfont$\square\quad$}{\popQED\@endpefalse\parr}

\newcommand{\labheadu}[1]{\textup{#1.}}

\newcommand{\labhi}[1]{\labheadi{\arabic{#1}}}

\renewcommand{\labelenumi}{\labhi{enumi}}

\newenvironment{nums}[1]{\newcommand{\no}{#1}\begin{enumerate}}{\end{enumerate}}
\newcommand{\eqn}[1]{\begin{equation}#1\end{equation}}
\newcommand{\equ}[1]{\begin{equation*}#1\end{equation*}}

\newcounter{col}
\newcounter{coll}
\newcommand{\mt}[3]{\multicolumn{#1}{#2}{#3}}
\newcommand{\news}{\\\hline}
\newcommand{\refcol}[1]{\addtocounter{col}{#1}}
\newcommand{\fcol}{\setcounter{coll}{\value{col}}}
\newcommand{\mc}[3]{&\mco{#1}{#2}{#3}}
\newcommand{\nc}[2]{\mc{1}{#1}{#2}}
\newcommand{\mco}[3]{\mt{#1}{#2|@{\refcol{#1}}}{#3}}
\newcommand{\mcu}[3]{\mco{#1}{|#2}{#3}}
\newcommand{\ncu}[2]{\mcu{1}{#1}{#2}}
\newcommand{\mtco}[2]{\mt{\value{coll}}{#1}{#2}}
\newcommand{\mtc}[1]{\mtco{c}{#1}}

\newcommand{\lonu}[3]{%
\setcounter{col}{0}
\begin{longtable}{#1}
\hline#2
\fcol
\endfirsthead
\hline#2
\endhead
\mtc{}\\
\mtc{\textit{Continuation on the next page}}
\endfoot
\endlastfoot
\hline#3\news\end{longtable}}

\newcommand{\sut}[1]{%
  \vcenter{%
    \Let@ \restore@math@cr \default@tag
    \baselineskip\fontdimen10 \scriptfont\tw@
    \advance\baselineskip\fontdimen12 \scriptfont\tw@
    \lineskip\thr@@\fontdimen8 \scriptfont\thr@@
    \lineskiplimit\lineskip
    \ialign{\hfil$\m@th\scriptstyle##$&$\m@th\scriptstyle{}##$\hfil\crcr
      #1\crcr
    }%
  }%
}

\makeatother

\renewcommand{\ge}{\geqslant}
\renewcommand{\le}{\leqslant}

\newcommand{\fa}{\,\forall\,}

\newcommand{\es}{\varnothing}
\newcommand{\eqi}{\equiv}

\newcommand{\subs}{\subset}

\newcommand{\cln}{\colon}

\newcommand{\Lra}{\Leftrightarrow}
\newcommand{\Longlra}{\Longleftrightarrow}

\newcommand{\deq}{\stackrel{\dep}{\Longlra}}

\newcommand{\ol}{\overline}

\newcommand{\sco}{,\ldots,}

\newcommand{\suml}[2]{\sum\limits_{{#1}}^{{#2}}}
\newcommand{\sums}[1]{\sum\limits_{{#1}}}

\newcommand{\ha}[1]{\left\langle#1\right\rangle}
\newcommand{\br}[1]{\bigl(#1\bigr)}
\newcommand{\Br}[1]{\Bigl(#1\Bigr)}
\newcommand{\ter}[1]{\textup{(}#1\textup{)}}

\newcommand{\bc}[1]{\bigl\{#1\bigr\}}

\newcommand{\ga}{\gamma}

\newcommand{\la}{\lambda}

\newcommand{\om}{\omega}
\newcommand{\mbb}{\mathbb}

\newcommand{\Z}{\mbb{Z}}

\newcommand{\pd}{\partial}

\DeclareMathOperator{\dep}{def}
\DeclareMathOperator{\trd}{triod}
\DeclareMathOperator{\adi}{adiag}

\begin{document}

\author{Styrt O.\,G.\thanks{Russia, MIPT, oleg\_styrt@mail.ru}}
\title{The $1$\dh cycle group\\
of the deleted product of a graph}
\date{}

\maketitle






\section*{The notations used}

\lonu{|>{$}l<{$}|p{9cm}|}
{\ncu{p{2cm}}{Expression} \nc{p{8cm}}{Meaning}}{%
\Z_n & the ring $\{0\sco n-1\}$ of residues modulo~$n$
\news
\chi_x & the indicator function of an element~$x$}

\section{Introduction}\label{introd}

Let $L=(V,E)$ be an arbitrary graph. Fix arbitrary directions of all its edges.
By a~\emph{setting} (of integers on edges of~$L$), we mean a~map $E\to\Z$.
The set~$\Z^E$ of all settings is an abelian group with respect to pointwise addition.
A~setting is called a~\emph{$1$\dh cycle} if, for any vertex, the sums of values on incoming and outcoming edges are equal.
Clearly, all $1$\dh cycles form a~subgroup $C=C(L)\subs\Z^E$.
For an edge $e$ from $u$ to $v$, define settings $uv:=\chi_e$ and $vu:=-\chi_e$.
For a~path $v_0v_1\ldots v_k$, define a~setting $v_0v_1\ldots v_k:=\suml{i=1}{k}v_{i-1}v_i$; 
in the case $v_0=v_k$, this setting is a~$1$\dh cycle and will also be denoted by $(v_0v_1\ldots v_{k-1})$.

From here, assume that there is a~graph~$K$ with fixed directions of edges, and $L$ is its \emph{deleted product} in which:
\begin{itemize}
\item vertices are all ordered pairs $a\times b$ of \emph{distinct} vertices $a,b$ of the graph~$K$;
\item edges: $ab\times c$ from $a\times c$ to $b\times c$ and $c\times ab$ from $c\times a$ to $c\times b$ 
as the graph~$K$ has an edge from~$a$ to~$b$.
\end{itemize}

If the graph~$K$ has a~path $\ga=a_0\ldots a_k$ and a~vertex $b\notin\ga$, 
then the graph~$L$ has paths $\ga\times b:=a_0\times b,\ldots,a_k\times b$ and $b\times\ga:=b\times a_0,\ldots,b\times a_k$. 

Give the main examples of $1$\dh cycles in~$L$ (vertices with distinct notations are supposed to be distinct):
\begin{nums}{-1}\renewcommand{\labhi}[1]{\textup{\arabic{#1}}}\renewcommand{\labelenumi}{\labheadu{\arabic{enumi}}}
\item\label{to} for edges $ba_j$ ($j\in\Z_3$)\ti 
$\trd(a_0a_1a_2,b):=\sums{j\in\Z_3}(a_{j-1}\times a_jba_{j+1}+a_{j-1}ba_j\times a_{j+1})$;
\item\label{ad} for a~cycle $\ga=(a_0a_1\ldots a_{k-1})$\ti 
$\adi(\ga):=\sums{j\in\Z_k}(a_{j-1}\times a_ja_{j+1}+a_{j-1}a_j\times a_{j+1})$;
\item\label{cyl} for a~cycle~$\ga$ and a~vertex $b\notin\ga$\ti $\ga\times b$ and $b\times\ga$;
\item\label{bor} for an integer $k\ge0$ and paths $\ga_i=a_ic_1c_2\ldots c_kb_i$ ($i=0,1$)\ti 
\equ{
\pd(\ga_0\times\ga_1):=\ga_0\times a_1+b_0\times\ga_1-\ga_0\times b_1-a_0\times\ga_1;}
note that the case $k=0$ gives for non-adjacent edges $e_i=a_ib_i$ ($i=0,1$) the \emph{bound} 
$\pd(e_0\times e_1):=e_0\times a_1+b_0\times e_1-e_0\times b_1-a_0\times e_1$.
\end{nums}

Two $1$\dh cycles in~$L$ are called \emph{homological} 
if their difference is an integer linear combination of bounds $\pd(e_0\times e_1)$. 
Denote by~$H_1$ the group of all $1$\dh cycles in~$L$ up to homologicity.

The main result of the paper is the following theorem.

\begin{theorem}\label{main} The group~$H_1$ is generated by $1$\dh cycles \ref{to}---\ref{cyl} and \ref{bor} for $k\ge1$.
\end{theorem}

Equivalently, Theorem~\ref{main} states that \emph{all} $1$\dh cycles \ref{to}---\ref{bor} generate~$C$.

\section{Proofs of the results}

This section is devoted to proving Theorem~\ref{main}.

Let $\om$ be an arbitrary setting of a~graph $L=(V,E)$. 
Extend it on \emph{all} directed edges of~$L$ by the rule $\om(vu)=-\om(uv)$.
For a~subset $S\subs V^2$, denote by $\om(S)$ the sum of the numbers $\om(uv)$ over all \emph{directed} edges $uv\in S$. 
It is obvious that 
\equ{
\Br{\om\in C(L)}\quad\quad\Lra\quad\quad\Br{\fa v\in V\quad\om\br{\{v\}\times V}=0}.}
Besides, to each \emph{directed edge} $uv$, corresponds a~\emph{setting} $uv=\chi_{uv}-\chi_{vu}$.

\begin{lemma} If $\om\in C(L)$ and $U\subs V$, then $\om(U\times\ol{U})=0$.
\end{lemma}

\begin{proof} It follows from skew symmetricity of~$\om$ that $\om(U^2)=0$. Hence, 
\equ{
\om(U\times\ol{U})=\om(U\times V)=\sums{v\in U}\om\br{\{v\}\times V}=0.\qedhere}
\end{proof}

Now path directly to proving Theorem~\ref{main}. 
Let $B\subs C$ be the subgroup generated by $1$\dh cycles \ref{to}---\ref{bor}. 
It is required to prove that $B=C$.
Use induction on $m$\ti the number of edges of the graph~$K$. 
For $m=0$, there is nothing to prove. 
From here, assume that $m>0$ and, for all graphs with fewer edges, the assertion holds.

For an arbitrary graph~$K'$, denote by~$G_{K'}$ the group of settings of its deleted product.
Then, in~$L$, each $1$\dh cycle of type~\ref{bor} (in the same notations) satisfies the following relations:
\begin{itemize}
\item If $k\ge1$, then 
\equ{
\pd(\ga_0\times\ga_1)\in(a_0c_1\times a_1-a_0c_1\times b_1+G_{K-a_0c_1})\cap(b_0\times a_1c_1-a_0\times a_1c_1+G_{K-a_1c_1}),}
hence, $a_0c_1\times a_1-a_0c_1\times b_1\in B+G_{K-a_0c_1}$ and $a_0\times a_1c_1-b_0\times a_1c_1\in B+G_{K-a_1c_1}$.
\item If $k=0$, then 
\equ{
\pd(e_0\times e_1)\in(a_0b_0\times a_1-a_0b_0\times b_1+G_{K-a_0b_0})\cap(b_0\times a_1b_1-a_0\times a_1b_1+G_{K-a_1b_1}),}
hence, $a_0b_0\times a_1-a_0b_0\times b_1\in B+G_{K-a_0b_0}$ and $a_0\times a_1b_1-b_0\times a_1b_1\in B+G_{K-a_1b_1}$.
\end{itemize}

Choose in the graph~$K$ an arbitrary edge $ab$. Define (sub-)graphs
\begin{itemize}
\item $K':=K-ab\subs K$;
\item $L'\subs L$\ti the deleted product of the graph~$K'$;
\item $M\subs K$\ti the induced subgraph on all vertices of~$K$ except $a$ and~$b$.
\end{itemize}
On the group~$\Z^E$, define the relation~$\eqi$ of congruence modulo the subgroup $B+G_{K'}$.
By the induction claim, $C(L')\subs B$. 
At the same time, $B\subs C$ and $G_{K'}\cap C=C(L')$. 
Consequently, $(B+G_{K'})\cap C=B+(G_{K'}\cap C)=B+C(L')=B$. 
In other words, the subgroup~$B$ consists exactly of all elements $\om\in C$ such that $\om\eqi0$.
So, the required equality $B=C$ is equivalent to the relation
\eqn{\label{cytr}
\fa\om\in C\quad\quad\om\eqi0.}

It is obvious that
\eqn{\label{sec}
\fa\om\in\Z^E\quad\quad
\om\eqi\sums{c\ne a,b}\br{\om(ab\times c)\cdot(ab\times c)+\om(c\times ab)\cdot(c\times ab)}.}

On all vertices of~$K$ except $a$ and~$b$, define an equivalence relation~$\sim$ by the rule 
\equ{
(c\sim c')\deq(ab\times c\eqi ab\times c',c\times ab\eqi c'\times ab)
\Longlra(ab\times c-ab\times c',c\times ab-c'\times ab\in B+G_{K'}).}

It follows from above that
\begin{nums}{-1}
\item\label{pat} if there are paths $ab_1\ldots b_ka'$ and $cb_1\ldots b_kc'$, where $k\ge1$, $b_1=b$
and all vertices $a,a',c,c',b_1\sco b_k$ are pairwise distinct, 
then $ab\times c-ab\times c',c\times ab-c'\times ab\in B+G_{K'}$;
\item\label{adj} if an edge $cc'$ is non-adjacent with $ab$, then $ab\times c-ab\times c',c\times ab-c'\times ab\in B+G_{K'}$.
\end{nums}
Thus, in each of the cases \ref{pat} and~\ref{adj}, the relation $c\sim c'$ holds;
the case~\ref{adj} generalizes it to any vertices $c,c'$ from the same connected component of the graph~$M$.

\begin{lemma}\label{cyc} Assume that, 
in the graph~$K$, some cycle~$\ga$ contains the edge $ab$ and satisfies one of the following conditions\:
\begin{nums}{-1}
\item\label{ext} the graph~$K$ contains an edge $cd$ \ter{$c\in\ga$, $c\ne a,b$, $d\notin\ga$}\~
\item\label{iso} the cycle~$\ga$ is chordless, and the graph~$K$ does not contain edges $cd$ \ter{$c\in\ga$, $d\notin\ga$}.
\end{nums}
Then \eqref{cytr} holds. 
\end{lemma}

\begin{proof} Let $\om\in C$ be an arbitrary element. We need to prove that $\om\eqi0$.

Suppose that $\ga=(c_0c_1\ldots c_{k-1})$, $c_0=b$, $c_{k-1}=a$.

For any vertex $d\notin\ga$, we have $0\eqi\ga\times d\eqi ab\times d$ and $0\eqi d\times\ga\eqi d\times ab$.
Note also that $0\eqi\adi(\ga)\eqi ab\times c_1+c_{k-2}\times ab$.
The graph~$M$ contains a~path $c_1\ldots c_{k-2}$, so, $c_1\sim\ldots\sim c_{k-2}$.
If $c\in\ga$ and $c\ne a,b$, then $c\sim c_1\sim c_{k-2}$, 
hence, $ab\times c\eqi ab\times c_1$ and $c\times ab\eqi c_{k-2}\times ab\eqi-ab\times c_1$.
From above, due to~\eqref{sec}, we obtain that
\eqn{\label{prd}
\begin{aligned}
\om\eqi&\sums{c\ne a,b}%
       \br{\om(ab\times c)\cdot(ab\times c)+\om(c\times ab)\cdot(c\times ab)}\eqi\\
   \eqi&\sums{\sut{&c\in\ga,\\&c\ne a,b}}%
       \br{\om(ab\times c)\cdot(ab\times c)+\om(c\times ab)\cdot(c\times ab)}\eqi\\
   \eqi&\sums{\sut{&c\in\ga,\\&c\ne a,b}}%
       \br{\om(ab\times c)\cdot(ab\times c_1)-\om(c\times ab)\cdot(ab\times c_1)}\eqi\\
   \eqi&\Br{\sums{\sut{&c\in\ga,\\&c\ne a,b}}%
       \br{\om(ab\times c)+\om(c\times ba)}}\cdot(ab\times c_1).
\end{aligned}}

If \ref{ext} holds, then (in the notations above) $d\sim c\sim c_1$, $0\eqi ab\times d\eqi ab\times c_1$.

In the case~\ref{iso}, set $U:=\bc{(c_i,c_j)\cln 0\le j<i\le k-1}\subs V$, and then
\equ{
0=\om(U\times\ol{U})=\sums{\sut{&c\in\ga,\\&c\ne a,b}}\br{\om(ab\times c)+\om(c\times ba)}.}

Thus (see~\eqref{prd}), in each of the cases \ref{ext} and~\ref{iso}, the congruence $\om\eqi0$ holds.
\end{proof}

Let $P_i$ ($i=0\sco r$) be all connected components of~$K$. Suppose that $a,b\in P_0$.

\begin{lemma}\label{neq} If $K$ is an acyclic graph, $\deg a=1$, $i\in\{0\sco r\}$, 
and not all vertices $c\in P_i$ \ter{$c\ne a,b$} are equivalent, 
then $i=0$, $\deg b=3$, and each vertex from~$P_0$ except~$b$ has degree less than~$3$.
\end{lemma}

\begin{proof} Let $N\subs P_0$ be the set of all vertices adjacent with~$b$ except~$a$.

As shown before, in each connected component of~$M$, all vertices are equivalent.
At the same time, 
these components are exactly all $P_i$ ($i>0$) and the connected components $[c]\subs P_0$ of all vertices $c\in N$.
Hence, $i=0$, and not all vertices in~$N$ are equivalent (thus, $|N|\ge2$).
Assume that $|N|\ge3$.
For any distinct vertices $c,c',a'\in N$, 
there are paths $aba'$ and $cbc'$, all vertices $a,a',c,c',b$ being pairwise distinct, so, $c\sim c'$.
Therefore, in~$N$, all vertices are equivalent, a~contradiction.
Consequently, $|N|=2$, $\deg b=|N|+1=3$.

Suppose that, in~$P_0$, there exists a~vertex $b'\ne b$ of degree at least~$3$.
Then there exist a~path $b_1\ldots b_k$ ($k\ge2$, $b_1=b$, $b_k=b'$) and distinct vertices $a',c'\ne b_{k-1}$ adjacent with~$b'$. 
The set~$N$ consists of two non-equivalent vertices $b_2$ and~$c$. 
Thus, there are paths $ab_1\ldots b_ka'$ and $cb_1\ldots b_kc'$ 
such that $b_1=b$ and all vertices $a,a',c,c',b_1\sco b_k$ are pairwise distinct. 
Therefore, $c\sim c'$.
The graph~$M$ contains a~path $b_2\ldots b_kc'$, hence, $b_2\sim c'\sim c$.
At the same time, the vertices $b_2$ and~$c$ are non-equivalent, a~contradiction.
\end{proof}

Before, the choice of an edge $ab$ of the graph~$K$ was supposed to be arbitrary; 
now let us precise this choice 
(having influence on a~number of defined objects, 
in part, a~graph~$K'$, a~group~$G_{K'}$, relations $\eqi$ and~$\sim$, numbering connected components~$P_i$) 
so that \eqref{cytr} holds.

Assume that the graph~$K$ contains a~cycle. 
Then it contains a~chordless cycle~$\ga$. 
If there exists an edge $cd$ \ter{$c\in\ga$, $d\notin\ga$}, then choose an edge $ab$ of~$\ga$ not containing~$c$ (it exists). 
Otherwise, choose any edge $ab$ of~$\ga$.
In each case, one can use Lemma~\ref{cyc} and obtain~\eqref{cytr}.

Now assume that the graph~$K$ is acyclic. 
Then it contains a~leaf~$a$; 
chhose it so that a~(unique) vertex~$b$ adjacent with~$a$ has the least possible degree.
For the edge $ab$, prove~\eqref{cytr}.

In the set $\{0\sco r\}$, define the subset~$I$ of all~$i$ 
such that not all vertices $c\in P_i$ \ter{$c\ne a,b$} are equivalent.
By Lemma~\ref{neq}, if $I\ne\es$, then 
\eqn{\label{exc}
I=\{0\}; \quad\quad\quad \deg b=3; \quad\quad\quad \fa b'\in P_0-\{b\} \quad\quad \deg b'<3=\deg b.}

For brevity, we will identify a~subset of vertices of a~graph with the subgraph induced on it.
In the set~$V$, define subsets 
$X_i:=V\cap\br{\{a\}\times P_i}$, $Y_i:=V\cap\br{P_i\times\{a\}}$ ($i=0\sco r$), 
and $Z:=V\cap(P_0\times P_0)$\ti the deleted product of~$P_0$.
The graph~$L$ does not contain edges $uv$ \ter{$u\in Z$, $v\notin Z$}. Hence, $C=C(Z)\oplus C(V-Z)$.

For $\om\in C$ and $i\in\{0\sco r\}$, set 
\equ{
\om_i:=\sums{\sut{&c\in P_i,\\&c\ne a,b}}\br{\om(ab\times c)\cdot(ab\times c)+\om(c\times ab)\cdot(c\times ab)}.}
Due to~\eqref{sec}, if $\om\in C$, then $\om\eqi\suml{i=0}{r}\om_i$.

\begin{lemma} If $\om\in C$ and $i\notin I$, then $\om_i\eqi0$.
\end{lemma}

\begin{proof} Note that 
\equ{\begin{aligned}
0=\om(X_i\times\ol{X}_i)=&\sums{\sut{&c\in P_i,\\&c\ne a,b}}\om(ab\times c);\\
0=\om(Y_i\times\ol{Y}_i)=&\sums{\sut{&c\in P_i,\\&c\ne a,b}}\om(c\times ab).
\end{aligned}}
Therefore, $\om_i\in\ha{ab\times c-ab\times c',c\times ab-c'\times ab\cln c,c'\in P_i,\,c,c'\ne a,b}_{\Z}\subs B+G_{K'}$.
\end{proof}

\begin{imp}\label{par} For any $\om\in C$, we have $\om\eqi\sums{i\in I}\om_i$.
\end{imp}

According to Corollary~\ref{par}, if $I=\es$, then \eqref{cytr} holds, and, if $I=\{0\}$, then 
\equ{
\fa\om\in C(V-Z)\quad\quad\om\eqi\om_0=0,}
i.\,e. $C(V-Z)\subs B+G_{K'}$. 
Now we can assume that $I\ne\es$. 
Then \eqref{exc} holds. 
In part, $I=\{0\}$. 
Hence, $C(V-Z)\subs B+G_{K'}$. 
By construction, any leaf $a'\in P_0$ is adjacent with (a~unique) vertex $b'\in P_0$ 
such that $\deg b'\ge\deg b$ and, by~\eqref{exc}, $b'=b$. 
Thus, $P_0$ is a~tree in which the vertex~$b$ of degree~$3$ is adjacent with each leaf, 
i.\,e. a~triodic graph~$K_{3,1}$ with parts $\{a,a_1,a_2\}$ and~$\{b\}$.
So, its deleted product~$Z$ is a~triodic cycle $\la:=\trd(aa_1a_2,b)\in B$.
Therefore, $C(Z)=\ha{\la}_{\Z}\subs B$. 
Finally, $C=C(Z)\oplus C(V-Z)\subs B+G_{K'}$, i.\,e. \eqref{cytr} holds.

Thus, in any case (for an appropriate choice of an edge $ab$ of the graph~$K$), the relation~\eqref{cytr} holds, hence, $B=C$. 
This completely proves Theorem~\ref{main}.

\end{document}